\documentclass[a4paper,11pt]{article}
\usepackage[margin=28.5mm,top=26mm,bottom=26mm,headheight=14pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{lmodern,microtype}
\usepackage{fancyhdr,xcolor,booktabs}
\definecolor{ink}{HTML}{143B55}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink,
 pdftitle={Kernels of every finiteness length in a single torsion-free group},
 pdfauthor={Rongyan Yao, Jiang Yang, Xin Zhang}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathsf F}
\newcommand{\C}{\mathcal C}
\newtheorem*{retract}{Remark (A common retract)}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\title{Kernels of every finiteness length in a single torsion-free group}
\author{Rongyan Yao \and Jiang Yang \and Xin Zhang\thanks{Corresponding author.}}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Kernels of every finiteness length\\[4pt]
in a single torsion-free group\par}
\vspace{9pt}
{\large Rongyan Yao\qquad Jiang Yang\qquad Xin Zhang*\par}
\vspace{3pt}
{\small *Corresponding author\par}
\end{center}
\vspace{3pt}
\begin{abstract}
We construct a torsion-free group $G$ of type $F_\infty$ with a split
epimorphism $(\alpha,\beta):G\to\Z^2$. For every integer $n\ge0$, the kernel
of $n\alpha+\beta$ has type $F_n$ and free abelian homology of
countably infinite rank in every degree above $n$. This answers
Schesler's Problem 21.119 in the Kourovka Notebook. On the associated
character circle we compute the homotopical and homological BNSR
invariants. Both sequences decrease strictly at every step and have
non-open intersections, answering two questions discussed by Spahn and Zaremsky. For
every $L\le\Z^2$, we describe the integral homology of its inverse
image as a permutation module for $\Z^2/L$. For cyclic covers we
compute the least period of the remainder after subtracting the
linear term in each Betti number and prove that the Wang short exact sequence
splits equivariantly over the integers.
\end{abstract}

\section{Introduction}
A group has type $F_m$ if it admits a classifying space with finite
$m$-skeleton. Its \emph{finiteness length} is the supremum of such
$m$. For instance, length one means finite generation without finite
presentability. In Problem 21.119 of the Kourovka Notebook
\cite[p.~203]{KN}, E.~Schesler asks whether a single group $G$ admits
finite-index subgroups $G_n$ and homomorphisms $G_n\to\Z$ whose
kernels have length exactly $n$ for every $n\in\mathbb N$.
Our construction includes $n=0$.

The topology of a flag complex controls the finiteness properties of
the canonical kernel in the construction of Bestvina and Brady
\cite[Main Theorem]{BestBr}. Several later constructions realize
many lengths inside a single group. Bieri, Geoghegan and Kochloukova
\cite[Theorem B and Section 3]{BGK} find subgroups of every finite
length in Thompson's group $\F$. The characters used there are defined on
varying direct powers of $\F$. When there is more than one factor, the
embedded power fixes interior dyadic points and has infinite index.

For a fixed Houghton group $H_k$, $k\ge2$, Zaremsky
\cite[Corollaries 2.4 and 2.5]{Zar} obtains lengths $0,\dots,k-2$.
For the pure braid group on $k\ge3$ strands, the corresponding range
is $0,\dots,k-3$ \cite[Theorems 3.9 and 5.7 and Corollary 5.8]{ZPB}.
Indeed the kernels in that corollary have length $i-3$ for
$3\le i\le k$, and type $F_{k-2}$ already implies $F_\infty$
for such character kernels.
Kochloukova and Vidussi \cite[Corollaries 1.10 and 1.11]{KV} obtain
homological obstructions for pure braid groups and families of
poly-surface groups. These ranges grow as the ambient group varies.

We obtain every finite length by varying a character in a fixed
two-dimensional space on one group.

\begin{theorem}\label{thm:main}
There is a torsion-free group $G$ of type $F_\infty$ with a split
epimorphism $\pi=(\alpha,\beta):G\to\Z^2$ such that
$\chi_n=n\alpha+\beta$ is onto $\Z$ and $K_n=\ker\chi_n$ has type
$F_n$ for every integer $n\ge0$. Moreover,
\[
 H_j(K_n;\Z)\cong \bigoplus_{i=1}^{\infty}\Z
 \qquad(j>n).
\]
In particular, $K_n$ fails $FP_{n+1}(R)$ for $R=\Z$ and for every field $R$.
\end{theorem}

\begin{corollary}\label{cor:chain}
The group $G$ in Theorem~\ref{thm:main} admits a strictly descending chain of normal subgroups
$G_n$ of index $4^{n+1}$ and epimorphisms $f_n:G_n\to\Z$, $n\ge0$, such that
$\ker f_n$ has type $F_n$ and fails $FP_{n+1}(R)$ for $R=\Z$ and for every field $R$.
\end{corollary}

\paragraph{Restrictions on the ambient group.}
We recall two necessary conditions from the research note
\cite[Claims 1 and 2]{SMLK}. Type $F_m$ is invariant under passage to and from
finite-index subgroups \cite[Corollary 7.2.4]{Geo}. In fact any
group as in the question must have type $F_\infty$. For each
$n\ge2$, $G_n$ is an extension of a group of type $F_n$ by a
subgroup of $\Z$. For nonzero image, let $G_n$ act on the line
with integer vertices by translation through the image. There
are finitely many cell orbits and all stabilizers are the kernel. Brown's
criterion (Theorem~\ref{thm:brown}) gives $FP_n(\Z)$, and a
presentation for the kernel together with a stable letter and its
conjugation relations gives finite presentability. Thus $G_n$ has type $F_n$, also for zero image. Hence $G$ has
type $F_n$ for all $n\ge2$. In particular all the maps in the
question must have nonzero image, since every finite-index subgroup
of $G$ has type $F_\infty$.

Moreover, no
finite-index subgroup can have finite integral cohomological
dimension. Otherwise choose such a subgroup $N$ and an integer
$n\ge\max\{2,\operatorname{cd}_{\Z} N\}$. For a kernel $K$ of
length $n$ as in the problem, $J=K\cap N$ has the same length.
The projective dimension of $\Z$ over $\Z J$ is at most $n$,
since restriction preserves projectivity \cite[Chapter VIII]{BrownBook}.
In a free resolution finite through degree $n$, the image of the
$n$th differential is finitely generated and projective, the
latter by dimension shifting. Truncation gives $FP_\infty(\Z)$
for $J$. As $J$ is finitely presented, it has type $F_\infty$,
a contradiction.

The exclusion of Thompson's group in \cite[Claims 3 and 4]{SMLK}
uses extension of characters from subgroups of finite index.
The same idea gives a uniform bound for each power $P=\F^s$,
$s\ge1$. If $H\le P$ has finite index, each copy of
the infinite simple group $\F'$ \cite[Section 1.1]{BGK} acts
trivially on $P/H$. Thus $P'=(\F')^s\le H$. Since $P'$ is perfect,
$H'=P'$. Every homomorphism $H\to\Z$ therefore factors through
$H/P'$ and, after multiplication by a positive integer, extends
to $P$. Indeed one can first multiply $P/P'$ into its finite-index
subgroup $H/P'$. The original kernel is the intersection of $H$ with
the extended kernel and has finite index in it. By \cite[Theorems A and 3.2 and p.~271]{BGK},
the complement of $\Sigma^m(P)$ for $m\ge1$ is the
$(m-1)$-skeleton of a spherical $(2s-1)$-simplex. It stabilizes
at $m=2s$. By the kernel criterion (Theorem~\ref{thm:kernel}),
if the extended character is nonzero and its kernel has type
$F_{2s}$, that kernel has type $F_\infty$. For the zero map on $H$, the kernel is $H$,
of type $F_\infty$. Thus all finite lengths are at most $2s-1$.

\paragraph{How the lengths arise.}
For certain arithmetic groups, Schesler
\cite[Theorem 1 and the ensuing examples]{Sch} uses the support of a
character in a finite set of distinguished directions. Schesler and
Zaremsky \cite[Theorem 10.2]{SZ} obtain kernels of type $F_{k-1}$
failing $FP_k(\Z)$ for $1\le k\le3$ in finite-index commutator
subgroups of right-angled Coxeter groups associated to finite buildings.

The graph-wreath products of Kropholler and Martino \cite{KM}
relate finiteness to clique orbits and stabilizers. In our graph a
clique describes disjoint directed paths and at most one directed
cycle. Differences of endpoint values eliminate all labels on paths
and leave only the sum around a cycle. On a cycle with $r$ rising
arrows and one returning arrow, $(a,b)$ shifts this sum by $ra+b$.
In $K_n$ the shift is $(r-n)a$. Hence infinitely many orbits first
appear at size $n+1$. They survive in homology by a chain splitting.

This gives the finiteness length of $\pi^{-1}(L)$ for all $L\le\Z^2$
(Theorem~\ref{thm:class}).

\paragraph{Two questions about character invariants.}
The Bieri--Neumann--Strebel invariant \cite{BNS} and its higher
analogues \cite{BR,MMV} relate finiteness of kernels to the position
of characters on the character sphere $S(G)$. For a group of type
$F_\infty$, the homotopical invariants form a decreasing sequence
of open sets $\Sigma^m(G)$, $m\ge1$ (see also
\cite[Section 1]{ZPB}). Put $\Sigma^0(G)=S(G)$ and
$\Sigma^\infty(G)=\bigcap_{m\ge1}\Sigma^m(G)$. If the sequence
stabilizes, its intersection is open. In general, a countable
intersection of open sets need not be open.

Both questions below occur in the discussion by Spahn and Zaremsky
\cite[Sections 1.1 and 4.1]{SpZ}, first circulated in December 2020
and published in 2021. We use the numbering in Zaremsky's later
list \cite[Section 1]{ZOP}.
\begin{list}{}{\setlength{\leftmargin}{2em}\setlength{\itemsep}{2pt}}
\item \textbf{Problem 13.} Is $\Sigma^\infty(G)$ open in $S(G)$
for every group $G$ of type $F_\infty$?
\item \textbf{Problem 18.} Is there a single group $G$ of type
$F_\infty$ for which $\Sigma^{m+1}(G)\subsetneq\Sigma^m(G)$
for every $m\ge1$?
\end{list}
The openness question appears just before Definition 1.1 in
\cite{SpZ}. The final paragraph of Section 4.1 there, following
Conjecture 4.3, discusses strictness starting at level zero and
suggests looking among groups of piecewise linear homeomorphisms
of the interval. The conjecture itself concerns a specific family
of Brown--Stein--Thompson groups.

Two computations of Zaremsky from 2017 illustrate why varying the
group matters. For the generalized Thompson groups the sequence
stabilizes at level two \cite[Theorem A]{ZTH}. For the pure braid
group $P_k$, $k\ge3$, one has \cite[Theorems 3.9 and 5.7]{ZPB}
\[
 \Sigma^{i-1}(P_k)\supsetneq\Sigma^i(P_k)\quad(1\le i\le k-2),
 \qquad \Sigma^{k-2}(P_k)=\Sigma^\infty(P_k).
\]
Thus the number of strict inclusions is unbounded as $k$ varies.
In the Stein group $F_{2,3}$, Spahn and Zaremsky
\cite[Theorem 3.9 and Corollary 4.2]{SpZ} obtain
$\Sigma^1\supsetneq\Sigma^2=\Sigma^\infty$ even though every
integer character has kernel of type $F_\infty$. More recently,
Ershov and Zaremsky \cite[Theorem 1.1]{EZ} showed that for the
McCool group $\mathrm{PSAut}_k$, $k\ge2$, the invariant is dense
at level $k-2$ and empty at level $k-1$. In all these examples
the intersection is open.

\paragraph{From kernels to accumulation.}
Finite-level openness implies that if $[\psi_i]\notin\Sigma^\infty(G)$
tends to a point of $\Sigma^\infty(G)$, the first level at which
$[\psi_i]$ is missing must tend to infinity. The Group Approximation
project recorded this observation in \cite[Section 1]{SMLO}.
Its companion note \cite[Section 3, Proposition 2]{SMLZ} observes
that strict descent follows from the kernel criterion if one
$F_\infty$ group has, for each $m\ge1$, a normal subgroup of
finiteness length $m$ with abelian quotient. Here the characters
must be defined on the same group. In Problem 21.119 they may be
defined on different subgroups of finite index. Sections 6 and 7 of the note
propose introducing distinct exceptional directions at successive
levels while keeping a limit direction in every invariant. The
note suggests elements with abelianization vectors $(1,n)$ and
an action with finitely many orbits on tuples of each length.
It also points to the sufficient condition for membership given by
Meinert's criterion for group actions. The construction of a single
group and the converse obstruction are left open there.

In our construction a cycle of length $r+1$ imposes precisely
$ra+b=0$ on the projection of its stabilizer. The characters
annihilating that line give the two classes $[\chi_r]$ and
$[-\chi_r]$ on the circle defined by $\pi$. Infinitely many orbits of these cycles contribute
independent classes to $H_{r+1}(K_r;\Z)$. In every smaller size
the number of clique orbits is finite. The kernel criterion and
a symmetry exchanging signs give the first failure at level $r+1$. The limit
classes $[\alpha]$ and $[-\alpha]$ belong to every invariant by
a separate kernel calculation. This gives a negative answer to
Problem 13 and an affirmative answer to Problem 18 using only
discrete characters. Theorem~\ref{thm:circle} determines each
invariant on this whole circle, including the irrational directions,
and gives the homological conclusions over $\Z$ and over every field.

The level-one calculation also follows from the graph-wreath criterion of de Mendon\c{c}a
\cite[Theorem 5.1]{Men}. For ordinary permutational wreath products,
Bartholdi, de Cornulier and Kochloukova \cite[Theorem 8]{BCK} give a
higher homological criterion using tuple stabilizers. Here we need only the tuples forming cliques.

\paragraph{Cyclic covers.}
Write $H_{n,d}=\chi_n^{-1}(d\Z)$ for $d\ge1$. Periodic corrections to
Betti numbers occur, for example, in the arrangement covers of Cohen
and Orlik \cite[Theorem 6.4]{CO}. For the general explanation over $\mathbb C$, fix a degree $j$
and work on the finite $\max\{2,j+1\}$-skeleton of a classifying space
of finite type. This preserves the fundamental group and degree-$j$
homology of the corresponding covers. On the one-dimensional
character torus defined by $\chi_n$, the boundary matrices have
Laurent polynomial entries. Their ranks are constant away from
finitely many points. Summing over the $d$th roots of unity as in
Denham and Suciu \cite[Theorem 2.5]{DS} gives a linear term in $d$
and a periodic correction. Li and Liu \cite[Proposition 2.5]{LL}
identify the normalized Betti number limit with the Laurent module
rank over a field.

We compute the coefficients of both terms by counting arrow patterns.
The first positive slope occurs in degree $n+1$. In that degree the
slope is one and the remainder has least period
$\operatorname{lcm}(1,\ldots,n)$ (Proposition~\ref{prop:betti}).
Proposition~\ref{prop:deck} describes the full action of the covering
group on integral homology. For the infinite cyclic cover, the order
of the deck transformation on the Laurent torsion submodule is the
least period in each degree (Corollary~\ref{cor:order}).
For finite covers we split the Wang short exact sequence over the
integral group ring of the deck group (Proposition~\ref{prop:wang}).

\section{Preliminaries}\label{sec:pre}
We fix notation and collect the results used to pass from a graph
action to finiteness properties, homology and character invariants.
We set $\operatorname{lcm}\varnothing=1$.
For entries with an arXiv version, result numbers refer to that version.

\subsection{Finiteness and group homology}
All groups are discrete. A classifying space for $H$ is a connected
CW complex $K(H,1)$ with fundamental group $H$ and contractible
universal cover. Type $F_\infty$ means that one such complex has
finitely many cells in each dimension. This is equivalent to having
type $F_m$ for every $m$. Every group has type $F_0$, and types $F_1$
and $F_2$ are finite generation and finite presentability, respectively
\cite[Propositions 7.2.1 and 7.2.2]{Geo}. Type $F_m$ is invariant
under passage to and from subgroups of finite index
\cite[Corollary 7.2.4]{Geo}. Finite products of groups of
type $F_m$ have type $F_m$, also for $m=\infty$.

We use $R=\Z$ or a field, and left modules unless otherwise specified.
Type $FP_m(R)$ means that the trivial $RH$-module $R$ admits a
projective resolution finitely generated through degree $m$.
Type $F_m$ implies $FP_m(R)$. For modules over a ring with identity we use $FP_m$ in the same sense,
with the given module in place of the trivial one. The subscript
$\infty$ means that the condition holds for every $m$. For $m\ge2$, finite presentability
together with $FP_m(\Z)$ is equivalent to $F_m$
\cite[Section 1.2.5]{BGK}. For an $RH$-module $V$, write
$V_H=R\otimes_{RH}V$ for its coinvariants, with $R$ trivial on
the right. The homology $H_j(H;R)$ is computed by taking coinvariants
of a free resolution of $R$ and then homology. We use the homogeneous
bar resolution with basis $H^{p+1}$ over $R$ in degree $p$, with
diagonal left action and alternating deletion differential, and the
K\"unneth formula over $R$ \cite[Chapters I--III and V]{BrownBook}.
We write $b_j(H)=\dim_{\mathbb Q}H_j(H;\mathbb Q)$.

For $N\lhd H$, the action of $H/N$ on $H_j(N;\Z)$ is induced by
$x\mapsto hxh^{-1}$ for a lift $h$. Inner automorphisms act trivially
on homology. By the comparison theorem, two chain endomorphisms
of a free resolution lifting the identity on the resolved module
are chain homotopic \cite[Chapters I and III]{BrownBook}.
For an $H$-set $X$, the permutation module $\Z[X]$ has a basis
indexed by $X$ with the given action of $H$.

\begin{theorem}[Brown {\cite[Proposition 1.1]{Br}}, contractible case]
\label{thm:brown}
Suppose $H$ acts by cell-permuting homeomorphisms on a contractible
CW complex with finitely many cell orbits in dimensions at most $m$.
If each setwise stabilizer of a $q$-cell has type $FP_{m-q}(\Z)$ for
$0\le q\le m$, then $H$ has type $FP_m(\Z)$.
\end{theorem}

\subsection{Graphs and Thompson's group}
All graphs used to define groups are simple and may be infinite.
A clique is a \emph{finite} set of pairwise adjacent vertices.
We write $\C_q(\Lambda)$ for the cliques of size $q$ in $\Lambda$,
with $\C_0(\Lambda)=\{\varnothing\}$. The flag complex has one
$(q-1)$-simplex per nonempty $q$-clique. The right-angled Artin group
is
\[
 A_\Lambda=\langle x_v\ (v\in V\Lambda)\mid
 [x_v,x_w]=1\ \text{if }\{v,w\}\in E\Lambda\rangle.
\]
The Salvetti complex $X_\Lambda$ is the union of the coordinate tori
indexed by cliques with the CW topology. Each circle has one vertex
and one edge. For a finite graph, $X_\Lambda$ is a $K(A_\Lambda,1)$
with CAT(0) universal cover \cite[Section 2.6, Theorem 2.6]{Char}.
Every compact subset of a CW complex lies in a finite subcomplex \cite[Appendix A]{Hat}.
A group with a finite-dimensional classifying space is torsion-free
\cite[Chapter VIII]{BrownBook}.

A group $Q$ acting on $\Lambda$ by graph automorphisms acts on
$A_\Lambda$ by permuting the generators. The semidirect product
$A_\Lambda\rtimes Q$ is the graph-wreath product with vertex group
$\Z$ \cite{KM}. Write $Q_C$ for the setwise stabilizer of $C$ and
$Q\backslash\C_q(\Lambda)$ for the orbit set. For a set $I$,
$\Z^{(I)}$ denotes the group of finitely supported integer functions,
and $R[I]$ is the free $R$-module on $I$.

Let $D=\Z[1/2]\cap(0,1)$. Thompson's group $\F$ consists of the
increasing piecewise linear homeomorphisms of $[0,1]$ with finitely
many dyadic breakpoints and slopes integral powers of two
\cite[Section 1]{BB}. It acts on $D$. For finite $S\subset D$, let
$\F_S$ be its pointwise stabilizer.

\begin{theorem}[Brown and Geoghegan {\cite[Corollary 4.2 and Theorems 5.3 and 7.1]{BG}}]
\label{thm:bg}
The group $\F$ has type $F_\infty$, and $H_j(\F;\Z)\cong\Z^2$
for every $j\ge1$.
\end{theorem}

\subsection{Character invariants}
A character of $H$ is a homomorphism $\psi:H\to\R$. A nonzero
character is discrete if its image is cyclic. For $H$ finitely
generated, $S(H)$ denotes the sphere of nonzero characters up to
positive scaling, with the quotient topology. We use the
Bieri--Neumann--Strebel--Renz invariants in the conventions of
\cite[Section 2]{MMV} and \cite[Sections 1.2 and 1.3]{BGK}.
For $N\lhd H$ put $S(H,N)=\{[\psi]\in S(H):\psi(N)=0\}$.
Both invariants at level zero equal $S(H)$. For groups of type
$F_\infty$ we write $\Sigma^\infty(H)=\bigcap_{m\ge1}\Sigma^m(H)$
and similarly for $\Sigma^\infty(H;R)$.

For $H$ of type $F_m$ and $m\ge1$, take an equivariant height
function on the universal cover of a classifying space with finite
$m$-skeleton, with $H$ acting on $\R$ by translations via $\psi$.
Let $Y_t$ be the largest subcomplex of height at least $t$.
The condition $[\psi]\in\Sigma^m(H)$ means that for some $b\ge0$
every map $S^i\to Y_0$ extends over a ball in $Y_{-b}$ for
$0\le i<m$. In degree zero this requires joining any two points.
For the homological invariant, $[\psi]\in\Sigma^m(H;R)$ means that
$R$ is $FP_m$ over the monoid ring $R[H_\psi]$,
where $H_\psi=\{h\in H:\psi(h)\ge0\}$. The invariants are preserved
by automorphisms and decrease with $m$.

\begin{theorem}[Kernel criterion {\cite{BR}, \cite[Theorem 2.1]{MMV},
\cite[Theorem 1.1 and Corollary 1.2]{BGK}}]\label{thm:kernel}
Let $m\ge1$, let $H$ have type $F_m$ and let $N\lhd H$ with
$H/N$ finitely generated abelian.
Then $N$ has type $F_m$ if and only if
$S(H,N)\subseteq\Sigma^m(H)$. The same equivalence
holds for $FP_m(R)$ and $\Sigma^m(H;R)$ when $H$ has type
$FP_m(R)$. For the kernel of a discrete character one tests both signs.
\end{theorem}

\begin{theorem}[Action criterion, contractible case {\cite[p.~29, Theorem 3.2]{MMV}}]
\label{thm:mmv}
Let $m\ge1$. Suppose a group $H$ of type $F_m$ acts by cell-permuting
homeomorphisms on a contractible CW complex with finitely many cell
orbits through dimension $m$. Suppose all stabilizers of cells in
these dimensions have type $F_\infty$. Let $\psi:H\to\R$ be nonzero
on each such stabilizer $T$. If $[\psi|_T]\in\Sigma^{m-q}(T)$ for
every $q$-cell with $q\le m$, then $[\psi]\in\Sigma^m(H)$. The assertion
also holds with the homological invariants over $R$ throughout.
For $q=m$ only nonvanishing of the restriction is required.
\end{theorem}

There is no discreteness hypothesis. We also use the comparison
formulas of \cite[p.~27, Theorem 2.3]{MMV} for groups of type $F_\infty$,
\[
 \Sigma^1(H)=\Sigma^1(H;\Z),\qquad
 \Sigma^m(H)=\Sigma^2(H)\cap\Sigma^m(H;\Z)\quad(m\ge2).
\]

\section{The construction and its consequences}\label{sec:main}

\subsection{Clique orbits and homology}
We first give the two facts about graph-wreath products that enter
the construction. Put $A=A_\Lambda$ and $P=A\rtimes Q$, with the
action and notation of Section~\ref{sec:pre}.

The presentation of $A$ is read off from the two-skeleton of
$X_\Lambda$. For an infinite graph, the image of any map from a
sphere into $X_\Lambda$ lies in a finite subcomplex. The coordinates
of its cells involve only finitely many vertices, so the map factors
through $X_{\Lambda'}$ for a finite induced subgraph $\Lambda'$.
By the finite-graph result, every such map in dimension at least two
is null-homotopic there. The universal cover is thus a weakly contractible
CW complex. Whitehead's theorem \cite[Theorem 4.5]{Hat} makes it
contractible.

Choose a lift of the unique vertex. Each element of $Q$ lifts
uniquely to a map fixing this lift, so the lifts form an action
compatible with deck transformations. The action of $P$ on the
$q$-cells of the universal cover is given by
\begin{equation}\label{eq:cells}
 A\times\C_q(\Lambda),\qquad
 (b,h)\cdot(a,C)=(b\,h(a),hC).
\end{equation}
Here $a$ specifies the initial vertex of the lifted coordinate cube
when each coordinate edge is oriented by its positive generator.
Permutations preserve this initial vertex convention. In particular,
the stabilizer at $(1,C)$ is $Q_C$, and cell orbits correspond to
clique orbits. For $q=0$ the stabilizer is $Q$.

The next statement specializes Kropholler and Martino
\cite[Lemma 1.8 and Theorem A]{KM}. For a broader discussion of
graph-wreath products with infinite vertex groups, see
\cite[Appendix A]{FF}. We give a direct proof to keep track of the
cutoff. A $q$-cell corresponds to a $q$-clique, hence to a
$(q-1)$-simplex of the flag complex when $q>0$.

\begin{lemma}\label{lem:positive}
Suppose that $Q$ has type $F_\infty$ and that, for $1\le q\le m$,
there are finitely many $Q$-orbits on $\C_q(\Lambda)$ and every setwise
stabilizer has type $F_\infty$. Then $P$ has type $F_m$.
\end{lemma}
\begin{proof}
For $m=0$ the conclusion is automatic, and for the empty graph
$P=Q$. In the remaining cases \eqref{eq:cells} gives finitely many
orbits through dimension $m$. All cell stabilizers in these dimensions
have type $FP_{m-q}(\Z)$. Theorem~\ref{thm:brown} gives
$FP_m(\Z)$ for $P$. No condition on the signs of coordinate
permutations is needed for this application of Brown's criterion.

For $m\ge1$, a finite generating set for $Q$ and one $x_i$ for each vertex
orbit representative $v_i$ generate $P$. When $m\ge2$, take a finite
presentation for $Q$. Adjoin the $x_i$ and require $x_i$ to commute
with a finite generating set of $Q_{v_i}$. Define $x_{hv_i}=h x_i h^{-1}$.
If $hv_i=h'v_i$, then $(h')^{-1}h$ belongs to $Q_{v_i}$ and
commutes with $x_i$, proving independence of the choice of $h$. For one edge
$\{v,w\}$ per orbit impose $[x_v,x_w]=1$. Conjugation supplies all edge
relations. The resulting presentation defines the original semidirect
product, since the maps in both directions given by these formulas
respect the actions and are mutually inverse. The vertex stabilizers are finitely generated and the edge orbits are finite in number, so the presentation is finite.

This proves $F_1$ for $m=1$ and supplies the finite presentability
needed to deduce $F_m$ from $FP_m(\Z)$ for $m\ge2$.
\end{proof}

The next formula is the orbit form of the splitting in
\cite[Proposition 4.1(i)]{KM}. We record its chain-level proof to
specify where the stabilizer condition enters.

\begin{lemma}\label{lem:hom}
Suppose that every setwise clique stabilizer fixes its clique pointwise.
For $R=\Z$ or any field there is an isomorphism of $R$-modules
\begin{equation}\label{eq:hom}
 H_j(P;R)\cong
 \bigoplus_{q=0}^j\ \bigoplus_{[C]\in Q\backslash\C_q(\Lambda)}
 H_{j-q}(Q_C;R),
\end{equation}
where $Q_C$ is the stabilizer of a representative. In particular, each
orbit of $j$-cliques contributes a direct summand $R$ in degree $j$.
\end{lemma}
\begin{proof}
Let $D_*$ be the cellular chains of the universal cover over $R$. They
resolve $R$ over $RA$. Use the $P$-action of
\eqref{eq:cells}. Take the lifts of the standard cubes based at the
chosen vertex, and choose an
orientation for each orbit representative and transport it. This is
consistent by the pointwise stabilizer hypothesis. Thus $D_q$ has
permuted $R$-basis $A\times\C_q(\Lambda)$, with $A$ acting by left
translation and $Q$ acting diagonally. Its $A$-coinvariants have zero
differential. More explicitly, in the chosen orientations
\[
 \partial e_C=\sum_{v\in C}\epsilon(C,v)(x_v-1)e_{C\setminus\{v\}},
 \qquad \epsilon(C,v)\in\{1,-1\},
\]
since the two opposite faces differ by $x_v$.

Let $E_*$ be the homogeneous bar resolution over $RQ$, inflated to $P$.
The total complex of $D_*\otimes_R E_*$ with diagonal action and the usual tensor differential is a free
$RP$-resolution. Indeed its product basis has free action, since the
$Q$-component acts freely on the bar basis and $A$ acts freely on the
first coordinate in $D_q$. Exactness in positive degrees and the
augmentation in degree zero follow by the tensor product formula over
$R$ (the two complexes are free over $R$ and have homology $R$ only in
degree zero). Pass first to $A$-coinvariants and then to $Q$-coinvariants.
This computes coinvariants of the resolution, without assuming
that the coinvariant functor is exact. The only remaining differential in bidegree $(q,p)$ is $(-1)^q\partial_E$. The complex splits by $q$ into the degree shifts of
$(R[\C_q(\Lambda)]\otimes_R E_*)_Q$. The part for a single orbit is
$(E_*)_{Q_C}$, by sending a tensor supported at $hC$ with second factor
$e$ to the class of $h^{-1}e$. Replacing $h$ by $hs$ for $s\in Q_C$ does not
change this class. Diagonal translation of the tensor also leaves
the class unchanged. The inverse sends $[e]$ to $[C\otimes e]$. Restriction to $Q_C$ preserves freeness
since $RQ$ is free as a left $RQ_C$-module. This proves \eqref{eq:hom}.
\end{proof}

\subsection{The action on labelled arrows}
We need two features of the action of $\F$ on $D$.
First, $\F$ acts transitively on increasing tuples in $D$ of
each fixed length. Indeed, for each pair of corresponding gaps, including
the end gaps, subdivide both closed intervals into standard dyadic
intervals, then bisect individual intervals until the counts agree.
Matching the pieces in order gives the desired map. Second, the same construction
identifies every closed gap with $[0,1]$ by an allowed piecewise linear
change of coordinates. Thus the pointwise stabilizer $\F_S$ of a finite
subset $S\subset D$ is isomorphic to $\F^{|S|+1}$ by restriction to the
gaps. An increasing map preserving a finite set fixes that set pointwise.

Put $M=\Z^{(D)}$. The following use of the dyadic action is
closely related to \cite[Corollary 6.4]{KM}, where the two fixed
endpoints are included in the indexing set.
For every finite $S\subset D$,
\begin{equation}\label{eq:lamp}
 W_S=\Z^{(D\setminus S)}\rtimes\F_S\quad\text{has type }F_\infty.
\end{equation}
Indeed, $\F_S$ is of type $F_\infty$ by Theorem~\ref{thm:bg}
and the product description. Apply Lemma~\ref{lem:positive} at
every level on the complete graph on
$D\setminus S$. Every finite subset $T$ there has orbit determined by its
counts in the gaps of $S$ and stabilizer $\F_{S\cup T}$. The right-angled Artin group of this complete graph is
$\Z^{(D\setminus S)}$. This proves \eqref{eq:lamp}, including the
case $S=\varnothing$.

Define the simple graph $\Gamma$ with vertices $(x,y,k)\in D^2\times\Z$.
Regard a vertex as an arrow from $x$ to $y$ carrying label $k$. Call
it rising if $x<y$ and returning if $x\ge y$. Two distinct vertices are
adjacent precisely when their sources differ, their targets differ and
at most one of them is returning. The arrow $x\to x$ is allowed as a
vertex and does not give a loop in the simple graph.

For $L\le\Z^2$ set $Q_L=W_\varnothing\times L$. The group $\F$ moves
the endpoints simultaneously and leaves labels unchanged. An element
$(u,(a,b))\in M\times L$ changes the label on $x\to y$ by
\begin{equation}\label{eq:shift}
 u(y)-u(x)+\begin{cases}a&x<y,\\ b&x\ge y.\end{cases}
\end{equation}
These permutations preserve adjacency. Conjugating a shift by $h\in\F$
replaces $u$ by $u\circ h^{-1}$, so this is an action of $Q_L$.
Write
\[
 P_L=A_\Gamma\rtimes Q_L,\qquad G=P_{\Z^2}.
\]
Projection onto the last two coordinates defines $\pi=(\alpha,\beta)$
with $P_L=\pi^{-1}(L)$. The inclusion of the shift parameters
$(a,b)$ with $u=0$ splits $\pi$. These groups are torsion-free. Indeed, $\F$ preserves
a linear order and hence has no nonidentity element of finite order,
and a right-angled Artin group on a finite graph has a
finite-dimensional classifying space, hence is torsion-free. For any graph, each word uses
finitely many vertices and the corresponding induced subgroup
embeds by coordinate retraction. Finally, $M$ and $L$ are free
abelian, and torsion-freeness passes to extensions.

\begin{lemma}\label{lem:orbit}
Every clique stabilizer in $Q_L$ fixes its clique pointwise and has type
$F_\infty$. For fixed size there are finitely many ordered patterns of
unlabelled arrows, where a pattern records identifications and the
relative order of all endpoints. In a pattern consisting of paths all
labellings form one orbit. In every other pattern there is a unique
directed cycle. If it consists of $r$ rising arrows and one returning
arrow, the orbits of labellings correspond bijectively to
\begin{equation}\label{eq:orbit}
 \Z/\lambda_r(L),\qquad \lambda_r(a,b)=ra+b,
\end{equation}
via the sum of labels around the cycle.
\end{lemma}

\begin{proof}
Let $S$ be the endpoint set of $C$. The increasing component of a
stabilizer element fixes $S$ pointwise. Distinct sources then force
each arrow to be fixed. Functions supported off $S$ are unrestricted.
Let $\Delta_{C,L}:\Z^S\times L\to\Z^C$ record the shifts
\eqref{eq:shift}. Its kernel is free abelian of finite rank and
$\F_S$ acts trivially on it. Thus, even for $C=\varnothing$,
\[
 (Q_L)_C=W_S\times\ker\Delta_{C,L}.
\]
This group has type $F_\infty$ by \eqref{eq:lamp}.

Replace the endpoints by their ranks $1,\ldots,|S|$ and list the
resulting pairs in increasing order of source. This encodes the pattern
uniquely. Since $|S|\le 2|C|$, only finitely many patterns occur at
each size. Tuple transitivity identifies any two realizations of a
pattern before labelling. For fixed endpoints the label orbits are
the cosets of $\operatorname{im}\Delta_{C,L}$ in $\Z^C$.

Every endpoint has indegree and outdegree at most one. Each component is a directed path
or a directed cycle, with cycles of length one and two allowed. A directed cycle must contain a returning arrow, and there
is at most one such arrow in the entire clique. A returning
arrow on a path therefore rules out cycles altogether.

The potential calculation is the additive case of switching in
gain graphs \cite[Lemma 5.3]{Zas}. We include the integer argument.
For two labellings let $d_e$ be their difference on arrow $e$. Fix
$(a,b)\in L$ and subtract the prescribed $a$ or $b$ from each $d_e$.
On any path the residual differences can be realized as $u(y)-u(x)$
by assigning the initial value zero and adding successively. On a
cycle this works exactly when the residual sum is zero, which says
$\sum_{e\text{ on cycle}}d_e=ra+b$. Extend $u$ by zero off $S$.
Thus on a path there is no constraint, even if it contains a
returning arrow. On the unique cycle the possible changes in the sum
are exactly $\lambda_r(L)$. Conversely, choosing one common pair
$(a,b)$ realizing the change on the cycle leaves all path equations
solvable independently, since the components have disjoint endpoint
sets. All sums occur by varying one cycle label. This includes a loop,
for which the potential difference is zero.
\end{proof}

\subsection{Subgroups over the lattice and the proof of the main theorem}
We write $\lambda_r(L)=0$ for the trivial subgroup of $\Z$.
For $L\ne0$ this occurs precisely when $L$ is generated by a nonzero
multiple of $(1,-r)$. For $L=0$ it occurs for every $r$.
\begin{theorem}\label{thm:class}
For $L\le\Z^2$ define
\[
 d(L)=\min\{r\in\Z_{\ge0}:\lambda_r(L)=0\},
 \qquad \min\varnothing=\infty .
\]
If $d(L)=\infty$, then $P_L$ has type $F_\infty$.
If $d(L)=n<\infty$, then $P_L$ has type $F_n$ and fails
$FP_{n+1}(R)$ for $R=\Z$ and for every field $R$. Moreover $H_j(P_L;\Z)$ has a
free abelian direct summand of countably infinite rank whenever $j>n$.
\end{theorem}
\begin{proof}
By \eqref{eq:lamp}, $Q_L$ has type $F_\infty$. For $q\le d(L)$
a cycle in a $q$-clique has $r+1\le q$, and hence $\lambda_r(L)\ne0$.
Every nonzero subgroup of $\Z$ has finite index. Lemmas~\ref{lem:orbit}
and~\ref{lem:positive} give the claimed positive finiteness result.

Suppose $d(L)=n<\infty$. Take $x_0<\dots<x_n$ in $D$, with arrows
$x_i\to x_{i+1}$ for $0\le i<n$ and $x_n\to x_0$.
This is a clique after any labelling. For $n=0$ it is the single
arrow $x_0\to x_0$. Its cycle sum may be any integer and is invariant.
For $j>n+1$ adjoin $j-n-1$ rising arrows on disjoint new endpoint pairs.
Hence there are infinitely many orbits in every such degree as well.
There are only countably many cliques, since $D$ and $\Z$ are countable.
Equation~\eqref{eq:hom} yields the direct summands, also with coefficients
in every field. If $P_L$ had type $FP_{n+1}(R)$, tensoring a resolution finite
through degree $n+1$ with the trivial module would give finitely
generated $R$-modules in these degrees. As $R$ is Noetherian,
$H_{n+1}(P_L;R)$ would be finitely generated. This contradiction
proves the failure of $FP_{n+1}(R)$ and hence of $F_{n+1}$.

At size $n+1$ the only pattern with infinitely many orbits is the
displayed cycle. It uses every arrow, and the rising path visits the
endpoints in increasing order. Its contribution in degree $n+1$ is
one copy of $\Z$ per integer. The remaining terms are finitely generated
by the orbit and stabilizer conditions.
\end{proof}

For $H$ with finite Betti numbers write $B_H(z)=\sum_{j\ge0} b_j(H)z^j$.
Put
\[
 f(z)=\frac{1+z}{1-z},\qquad
 w(z)=\frac{f(z)}{1-zf(z)}=\frac{1+z}{1-2z-z^2}.
\]

\begin{lemma}\label{lem:W}
For finite $S\subset D$ and $s=|S|$ we have $B_{W_S}(z)=w(z)^{s+1}$. All integral homology
groups of every $P_L$ are free abelian.
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:bg}, $H_j(\F;\Z)\cong\Z^2$ for $j\ge1$, so
$B_\F=f$. In the complete graph defining $W_S$ a $p$-clique has one of
$\binom{p+s}{s}$ possible distributions among the gaps. Its stabilizer
in $\F_S$ is $\F^{p+s+1}$. Equation~\eqref{eq:hom} and the integral
K\"unneth theorem give free abelian homology and
\[
 B_{W_S}(z)=\sum_{p\ge0}\binom{p+s}{s}z^p f(z)^{p+s+1}
 =\left(\frac{f(z)}{1-zf(z)}\right)^{s+1}.
\]
Now every clique stabilizer for $Q_L$ is a product of $W_S$ with a
finite-rank free abelian group. Apply \eqref{eq:hom} again. Direct
sums preserve freeness, even when there are infinitely many orbits.
Since the stabilizers have type $F_\infty$, their homology in each
degree is finitely generated. There are at most countably many
orbits, so the rank in each degree is at most countable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:chain}]
Since $\lambda_r(0,1)=1$, we have $d(\Z^2)=\infty$. The solutions
of $na+b=0$ in $\Z^2$ form $\Z(1,-n)$. Hence $K_n=P_{\Z(1,-n)}$
and $\lambda_r(1,-n)=r-n$. Thus $d(\Z(1,-n))=n$. Also $\chi_n$ takes the value one on
the lift of $(0,1)$. Theorem~\ref{thm:class} gives the finiteness
assertions and an infinite-rank summand in each degree $j>n$.
By Lemma~\ref{lem:W} and its proof the entire group $H_j(K_n;\Z)$
is free abelian of at most countable rank. This proves
Theorem~\ref{thm:main}.

For proper nested subgroups take $m_n=2^{n+1}$,
$G_n=\pi^{-1}(m_n\Z^2)$ and $f_n=\chi_n|_{G_n}/m_n$.
These subgroups are normal of index $m_n^2$ and strictly decrease.
Each $f_n$ maps onto $\Z$ by evaluating on the lift of $(0,m_n)$.
Its kernel is $P_{m_n\Z(1,-n)}$, since for $(a,b)=m_n(x,y)$
the condition $na+b=0$ is equivalent to $y=-nx$. On this lattice the image of
$\lambda_r$ is $m_n(r-n)\Z$, so the first zero still occurs at $r=n$.
Theorem~\ref{thm:class} gives Corollary~\ref{cor:chain}.
\end{proof}

\begin{remark}\label{rem:two}
For $n=2$, the parameters in the kernel have the form $(t,-2t)$.
A loop sum changes by $-2t$, giving two residue classes. A two-arrow
cycle sum changes by $-t$, giving one class. On three points $x<y<z$,
the cycle $x\to y\to z\to x$ has net change $t+t-2t=0$.
Thus the kernel is finitely presented and its third integral homology
has infinite rank.
\end{remark}

\begin{retract}
One can preserve the indices and finiteness lengths in
Corollary~\ref{cor:chain} while prescribing a common retract.
For any group $U$ of type $F_\infty$, replace $G,G_n$ by $G\times U$,
$G_n\times U$ and precompose $f_n$ with the first projection.
The new kernels $\ker(f_n)\times U$ have type $F_n$. Retraction
onto $\ker(f_n)$ preserves the homology obstruction in degree $n+1$.
Their common retract $U$ can even contain every finitely presented
group, by the preprint \cite[Theorem 1.1]{OAI}. Only this last claim
uses that result. Such a $U$ has torsion. For arbitrary $U$, integral
homology of the products need not be free abelian.
\end{retract}

\subsection{The character circle}\label{sec:sigma}
Consider the character circle
\[
 S_\pi=\{[u\alpha+v\beta]:(u,v)\in\R^2\setminus\{(0,0)\}\}\subset S(G).
\]

\begin{theorem}\label{thm:circle}
For every $m\ge1$ and $R=\Z$ or any field,
\[
 S_\pi\setminus\Sigma^m(G)
 =S_\pi\setminus\Sigma^m(G;R)
 =\{[\chi_r],[-\chi_r]:0\le r<m\}.
\]
Consequently each step in both descending sequences is strict,
including the step from level zero to level one.
Neither $\Sigma^\infty(G)$ nor $\Sigma^\infty(G;R)$ is open in $S(G)$.
\end{theorem}
\begin{proof}
We first treat the discrete directions that decide the two questions.
For each $r\ge0$ the kernel of $\chi_r$ has type $F_r$ and fails
$FP_{r+1}(R)$ by Theorem~\ref{thm:class}. The kernel criterion puts
both signs of $\chi_r$ in both invariants through level $r$, with
level zero understood by definition. At level $r+1$ it excludes at least one sign for each invariant.
The automorphism of $G$ that fixes $\F$, negates the function in
$M$ and the two lattice coordinates, and sends the generator at
$(x,y,k)$ to the one at $(x,y,-k)$ interchanges the signs.
Indeed \eqref{eq:shift} is compatible with these assignments.
Thus both signs are excluded at every level above $r$.
In particular $[\beta]$ witnesses the first drop from level zero.

On the other hand, $\lambda_r(0,1)=1$ for every $r$, so
$\ker\alpha=P_{\Z(0,1)}$ has type $F_\infty$. The kernel criterion
now gives
\[
 [\chi_m]\in\Sigma^m(G)\setminus\Sigma^{m+1}(G),\qquad
 [\chi_m]=[\alpha+m^{-1}\beta]\longrightarrow
 [\alpha]\in\Sigma^\infty(G).
\]
The same statements hold for $\Sigma^m(G;R)$. Convergence takes
place in $S(G)$, so every neighbourhood of $[\alpha]$ meets the
complement of the intersection. This proves strict descent and
non-openness without using an action criterion.

\smallskip
\noindent\emph{The remaining real directions.}
Fix $m\ge1$ and let $\psi=u\alpha+v\beta$ represent a point of
$S_\pi$ outside the exceptional set in the statement. Let $Y$ be
the universal cover of $X_\Gamma$, with the action in \eqref{eq:cells}.
It is contractible and has finitely many $G$-orbits of cells in
each dimension by Lemma~\ref{lem:orbit}, since
$\lambda_r(\Z^2)=\Z$. This auxiliary action has stabilizers.
We use a height function only on the free model in
Section~\ref{sec:pre}. On $Y$ an equivariant height function would
force $\psi$ to vanish on vertex stabilizers
\cite[Remark 1.2]{Zar}.

For a $q$-cell, $0\le q\le m$, let $T$ be its stabilizer and
$C$ the corresponding clique. Up to conjugacy,
$T=(Q_{\Z^2})_C$. Put $N_T=\ker(\pi|_T)$. By
Lemma~\ref{lem:orbit}, $N_T$ is conjugate to $(Q_{\{0\}})_C$,
so both $T$ and $N_T$ have type $F_\infty$. The potential equations
in the same lemma give
\[
 T/N_T\cong\pi(T)=
 \begin{cases}
  \Z^2 &\text{if $C$ is acyclic, including $C=\varnothing$},\\
  \Z(1,-r)&\text{if its cycle has $r$ rising arrows}.
 \end{cases}
\]
Indeed the only constraint on a pair $(a,b)$ is $ra+b=0$ when
there is a cycle. In the first case $(u,v)\ne(0,0)$ ensures
$\psi|_T\ne0$. In the second, $r+1\le q\le m$ and $u-rv\ne0$
by the choice of $[\psi]$. This checks nonvanishing even at $q=m$.

The kernel criterion applied to $N_T\lhd T$ now gives
\[
 [\psi|_T]\in S(T,N_T)\subseteq
 \Sigma^\infty(T)\cap\Sigma^\infty(T;R).
\]
For $v\ne0$ and $u/v$ irrational the map
$(a,b)\mapsto ua+vb$ is injective on $\Z^2$. When $\pi(T)$ has rank two, $\psi(T)$ is dense in $\R$ and
the criterion supplies the entire circle $S(T,N_T)$. When $\pi(T)$ has rank one, it supplies both rays. This argument applies to the given
real character directly. Theorem~\ref{thm:mmv} gives the required
membership in both invariants of $G$.

\smallskip
\noindent\emph{Reduction to the two-dimensional action criterion.}
We give the homological step explicitly, following the argument
of Schmitt recorded in \cite[Remark 9.1 and Lemma 9.1]{MMV}.
Set $T^+=G_\psi\cap T$.
For every left coset $gT$ the intersection $gT\cap G_\psi$ is
nonempty since $\psi(T)\ne0$. If $x,y$ lie in this intersection and
$\psi(x)\le\psi(y)$, then $x^{-1}y\in T^+$. Thus the sets
$xT^+$ are nested and cover $gT\cap G_\psi$, even when there is
no least height. Hence $R[gT\cap G_\psi]$ is flat as a directed union of
free right $R[T^+]$-modules $R[xT^+]$ of rank one.
Summing over the cosets gives flatness of $R[G_\psi]$ over
$R[T^+]$ on the right, and
\[
 R[G_\psi]\otimes_{R[T^+]}R \ \xrightarrow{\ \cong\ }\ R[G/T],
 \qquad x\otimes 1\longmapsto xT .
\]
Indeed all representatives in the same coset give the same tensor
by the comparison of heights.

Since $[\psi|_T]\in\Sigma^\infty(T;R)$, induction of projective
resolutions shows that $R[G/T]$ is $FP_k$ over $R[G_\psi]$ for every
$k$. The cell stabilizers fix their cells pointwise by
Lemma~\ref{lem:orbit} and \eqref{eq:cells}. Hence $C_q(Y;R)$,
for $q\le m$, is a finite sum of these permutation modules.
The augmented cellular complex is exact, so its degree-$q$ terms
being $FP_{m-q}$ give $FP_m$ for $R$ over $R[G_\psi]$
\cite[Lemma 2]{BCK}. This is $[\psi]\in\Sigma^m(G;R)$.
For $m=1$ use the comparison in Section~\ref{sec:pre} with $R=\Z$.
For $m\ge2$ apply Theorem~\ref{thm:mmv} at level two, using the
same restrictions for $q\le2$, and intersect $\Sigma^2(G)$ with
$\Sigma^m(G;\Z)$.
\end{proof}

\begin{remark}
For $v\ne0$ and $u/v$ irrational, $\ker\psi=P_{\{0\}}$ has
finiteness length zero. Here $S(G,\ker\psi)=S_\pi$, which
contains $[\beta]\notin\Sigma^1(G)$. This is consistent with
$[\psi]\in\Sigma^\infty(G)$. Testing the global kernel tests
the entire circle, whereas the subgroups $N_T$ used in the proof
have type $F_\infty$ individually. No assertion is made about
membership outside $S_\pi$.
\end{remark}

\paragraph{The interval question.}
The group constructed here cannot realize the suggestion at the
end of \cite[Section 4.1]{SpZ}. Two arrows with the same endpoints
and distinct labels are nonadjacent. Their generators generate a
free group of rank two, as one sees by killing all other generators
of $A_\Gamma$. Extending by the identity outside the interval embeds
the group of increasing piecewise linear homeomorphisms of $[0,1]$
with finitely many breakpoints into its counterpart on the line.
Brin and Squier \cite[Theorem 3.1]{BS} exclude a nonabelian free
subgroup there. Thus Theorem~\ref{thm:circle} answers the general
existence question. The interval version would require a different
group.

\subsection{Finite cyclic covers and exact periods}\label{sec:betti}
We first count the Betti numbers of the finite-index subgroups
\[
 H_{n,d}=\chi_n^{-1}(d\Z),\qquad d\ge1.
\]
The corresponding cover of a classifying space of $G$ has cyclic deck group
of order $d$.

Let $\mathcal P_q$ be the finite set of ordered patterns of $q$ arrows
from Lemma~\ref{lem:orbit}, including the empty pattern for $q=0$.
For $T\in\mathcal P_q$ write $s(T)$ for the number of endpoints
counted without repetition. Define
\[
 o_{n,d}(T)=
 \begin{cases}
  1 & \text{if there is no cycle},\\
  \gcd(d,|r-n|) & \text{if the cycle has $r$ rising arrows},
 \end{cases}
 \qquad \gcd(d,0)=d.
\]

\begin{proposition}\label{prop:betti}
As a formal power series,
\begin{equation}\label{eq:betti}
 B_{H_{n,d}}(z)=\sum_{q\ge0}z^q
  \sum_{T\in\mathcal P_q} o_{n,d}(T)
   (1+z)^{s(T)+2-q}w(z)^{s(T)+1}.
\end{equation}
For each $j\ge0$ there are nonnegative integers $A_j$ and $C_{j,r}$
independent of $n$ and $d$ such that
\begin{equation}\label{eq:affine}
 b_j(H_{n,d})=C_{j,n}d+e_{j,n}(d),\qquad
 e_{j,n}(d)=A_j+
 \sum_{\substack{0\le r<j\\r\ne n}} C_{j,r}\gcd(d,|r-n|).
\end{equation}
Here $C_{j,r}>0$ for $0\le r<j$, $C_{j,r}=0$ for $r\ge j$, and
$C_{n+1,n}=1$. The least positive period of $e_{j,n}$ is
\begin{equation}\label{eq:period}
 M_{j,n}=\operatorname{lcm}\{\,|r-n|:0\le r<j,\ r\ne n\,\},
 \qquad\operatorname{lcm}\varnothing=1.
\end{equation}
In particular, the Betti numbers are bounded and periodic in $d$
through degree $n$, and $b_{n+1}(H_{n,d})-d$ has least positive
period $\operatorname{lcm}(1,\ldots,n)$.
\end{proposition}
\begin{proof}
The lattice defining $H_{n,d}$ is generated by $(1,-n)$ and $(0,d)$.
Its image under $\lambda_r$ is $(r-n)\Z+d\Z$. Thus $o_{n,d}(T)$
counts the orbits of pattern $T$. For a clique $C$ of this pattern, $\Delta_{C,L}$ has finite-index
image in $\Z^C$, since its cokernel parametrizes these orbits.
Thus $\ker\Delta_{C,L}$ has rank $s(T)+2-q$, using that this lattice
$L$ has rank two. Its classifying torus has Betti series
$(1+z)^{s(T)+2-q}$.
Together with Lemma~\ref{lem:W} this gives \eqref{eq:betti}, with
finitely many terms in each degree.

For $T\in\mathcal P_q$ put
\[
 h_j(T)=[z^{j-q}](1+z)^{s(T)+2-q} w(z)^{s(T)+1}.
\]
A coefficient with negative exponent is taken to be zero.
These are nonnegative integers, since $s(T)\ge q$ by distinctness
of the sources and $w$ has nonnegative coefficients. Sum $h_j(T)$
over the acyclic patterns to obtain $A_j$, and over those with
$r$ rising arrows on the cycle to obtain $C_{j,r}$. Grouping the
terms of \eqref{eq:betti} gives \eqref{eq:affine}, including the
convention $C_{j,r}=0$ when $r\ge j$.

For $0\le r<j$, take the increasing path on $r+1$ points closed
by a returning arrow and add $j-r-1$ disjoint rising arrows on new
points. This is a $j$-arrow pattern of weight one. Thus $C_{j,r}$
is positive. For $j=n+1$ and $r=n$ the cycle occupies all the
arrows, so there is just one such pattern and $C_{n+1,n}=1$.

In particular, the slope is positive exactly when $j>n$.
For every $r\ne n$ in the sum, $\gcd(d,|r-n|)$ is unchanged when
$d$ is increased by $|r-n|$. Thus $M=M_{j,n}$ is a period of $e_{j,n}$. At
$d=M$ every greatest common divisor in \eqref{eq:affine} is as
large as possible. Since every coefficient in the sum is positive,
the same maximum is attained exactly at multiples of $M$. In
particular, a positive period $p$ must satisfy $M\mid M+p$, hence
$M\mid p$. This also covers an empty sum, when $M=1$.
\end{proof}

\begin{remark}
Put $g_r=\gcd(d,|r-n|)$. In low degrees \eqref{eq:betti} gives
\[
 b_1(H_{n,d})=7+g_0,\qquad b_2(H_{n,d})=52+11g_0+g_1.
\]
Indeed $w=1+3z+7z^2+\cdots$. In degrees one and two the empty pattern
gives $5$ and $14$, and the three one-arrow patterns give $2+g_0$
and $24+8g_0$, respectively. For two arrows there are
five directed paths (all six orders except the decreasing one), and nine
disjoint pairs (three matchings with three admissible orientations each).
The remaining patterns are a loop and a disjoint rise in three possible
orders, and one two-cycle. This adds $14+3g_0+g_1$ in degree two.
In particular $b_2(H_{1,d})=63+d$. In the first case of
a nonconstant periodic remainder in the critical degree, $n=2$,
\[
 b_3(H_{2,d})=585+100\gcd(d,2)+d.
\]
To see the coefficients, note that the terms for $q=0,1,2,3$ in degree three are
\[
 34,\quad 156+36g_0,\quad 246+45g_0+11g_1,\quad
 132+19g_0+6g_1+g_2,
\]
respectively. For $q=3$, the acyclic patterns consist of a path of
length three, a two-arrow path and a disjoint edge, or three disjoint
edges. For the first type there are $12$ orders. Splitting four
points into two nonempty increasing runs gives $14$ choices, counting
the increasing order three times and every one-descent order once.
The second type gives $\binom53(2+4)=60$ choices, since the other
edge may point either way only for an increasing path. The third
gives $15$ matchings with four orientations each. A loop leaves two
rising arrows, giving $4+5\cdot3=19$ choices according as they meet
or are disjoint. A two-cycle leaves one rising arrow, giving
$\binom42=6$ choices. There is a unique three-cycle.

\end{remark}

\subsection{Integral homology as a module for the covering group}
We now determine how the covering group acts on homology.
Leary and Saadeto\u glu \cite[Corollary 7]{LS} give exact sequences
of modules for the standard infinite cyclic cover of a toric complex.
Papadima and Suciu \cite[Theorems 5.1 and 5.9]{PS} compute the free
and torsion parts over a field for more general characters of toric
complexes. See also Artal Bartolo et al.\ \cite{ACLM} for non-resonant
characters of right-angled Artin groups in characteristic zero.
In our construction $\chi_n$ vanishes on the entire Artin group.
The action comes from permuting its generators.

The natural decomposition in Kropholler and Martino
\cite[Proposition 4.1(i)]{KM}, applied with coefficients in the
group ring of the covering group, suggests a decomposition by
clique orbits. The point here is to determine the action of an
orbit stabilizer on the corresponding homology group. We use a
single resolution to keep that action explicit.

\begin{proposition}[The action on integral homology]\label{prop:deck}
For $L\le\Z^2$, let $D_L=\Z^2/L$ act on $H_j(P_L;\Z)$ by conjugation
through $G$. For $T\in\mathcal P_q$ put
\[
 X_L(T)=\begin{cases}
 \{*\}&\text{if $T$ is acyclic},\\
 \Z/\lambda_r(L)&\text{if the cycle has $r$ rising arrows}.
 \end{cases}
\]
On the second set, $(a,b)+L$ acts by translation by $ra+b$.
Let $\epsilon_L(T)=1$ if $X_L(T)$ is infinite and $0$ otherwise.
Writing $s=s(T)$ and setting $[z^i]=0$ for $i<0$, define
\[
 m_{j,L}(T)=[z^{j-q}](1+z)^{s+\operatorname{rank}L-q+\epsilon_L(T)}
                 w(z)^{s+1}.
\]
There is an isomorphism of $\Z[D_L]$-modules
\begin{equation}\label{eq:permutation}
 H_j(P_L;\Z)\cong
 \bigoplus_{q=0}^j\ \bigoplus_{T\in\mathcal P_q}
      \Z[X_L(T)]^{\oplus m_{j,L}(T)} .
\end{equation}
\end{proposition}
\begin{proof}
Put $Q=Q_{\Z^2}$. For each pattern the $Q_L$-orbits of cliques are
indexed by $X_L(T)$, with the indicated transitive action of $D_L$.
In fact a lift of $(0,1)$ adds one to any cycle sum.
Fix a clique $C$ of pattern $T$ with endpoint set $S$.
The cokernel of $\Delta_{C,L}$ has rank $\epsilon_L(T)$ by
Lemma~\ref{lem:orbit}. Thus $\ker\Delta_{C,L}$ has rank
$s+\operatorname{rank}L-q+\epsilon_L(T)$. The stabilizer product
in that lemma and Lemma~\ref{lem:W} show that a single orbit in
\eqref{eq:hom} contributes a free abelian group of rank $m_{j,L}(T)$.

The group $D_L$ permutes the $Q_L$-orbits of cliques. We must
check that a return to an orbit acts trivially on its homology.

Use the free resolution of $G$ from
Lemma~\ref{lem:hom}, with orientations chosen equivariantly for
the full group $Q$. Restrict it to $P_L$, over which it is still
free. After taking $P_L$-coinvariants, the part of clique degree $q$
is the $q$-fold shift of
\[
 (\Z[\C_q(\Gamma)]\otimes_\Z E_*)_{Q_L},
\]
where $E_*$ is the homogeneous bar resolution for $Q$. Left
translation by $g\in Q$ sends the orbit summand at $C$ to that at $gC$.
It implements conjugation on homology. Indeed, it preserves
augmentation and satisfies $g(xc)=(gxg^{-1})(gc)$ for $x\in P_L$.
It is thus a comparison map to the resolution with $P_L$-action
twisted by conjugation. Elements of $Q_L$ act trivially after
passage to coinvariants, so the action factors through $D_L$.

Let $J=(Q_L)_C$ and let $B_C$ be the stabilizer in $D_L$ of the
orbit $Q_L C$. Then
\[
 B_C=Q_LQ_C/Q_L\cong Q_C/J,\qquad
 Q_C=W_S\times\ker\Delta_{C,\Z^2},\qquad
 J=W_S\times\ker\Delta_{C,L}.
\]
Indeed $gC\in Q_L C$ exactly when $g\in Q_LQ_C$.
Since $W_S\le Q_L$, each element of $B_C$ has a representative
$g$ in the abelian second factor of $Q_C$. This $g$ centralizes
$J$. We only choose representatives individually, so no splitting
of $Q_C\to B_C$ is needed.

Under the orbit identification $[C\otimes e]\leftrightarrow[e]$
in Lemma~\ref{lem:hom}, the return map on $(E_*)_J$ is induced
by left multiplication $L_g$ on $E_*$. This is a $J$-linear chain
map lifting the identity on $\Z$. The comparison theorem makes it
$J$-linearly chain homotopic to the identity. Explicitly, on a bar
tuple $(x_0,\ldots,x_p)$ a homotopy is
\[
 P_p(x_0,\ldots,x_p)
 =\sum_{i=0}^p(-1)^i(x_0,\ldots,x_i,gx_i,\ldots,gx_p).
\]
For $a\in J$ we have $gax_i=agx_i$, so $P_p$ is $J$-linear.
This is where centralization is used. Normalizing $J$ alone would
give a map $L_g$ on coinvariants, but need not make this prism
$J$-linear.
To check the signs put
\[
 T_i=(x_0,\ldots,x_{i-1},gx_i,\ldots,gx_p)
       \qquad (0\le i\le p+1),
\]
where either block may be empty. In the boundary of the signed
$i$th term of $P_p$, deleting $x_i$ gives $T_i$, and deleting
$gx_i$ gives $-T_{i+1}$. Every other deletion cancels a term of
$P_{p-1}\partial$. Indeed, deleting an entry before the doubled
position lowers the prism index by one, and deleting one after it
lowers the face index by one in the opposite order of operations.
With $P_{-1}=0$ this gives
\[
 (\partial P_p+P_{p-1}\partial)(x_0,\ldots,x_p)
   =T_0-T_{p+1}=(L_g-1)(x_0,\ldots,x_p).
\]
At clique degree $q$ the differential is $D=(-1)^q\partial$.
Thus $\mathcal H=(-1)^qP$ satisfies
$D\mathcal H+\mathcal H D=L_g-1$ also on $J$-coinvariants.
Thus $B_C$ acts trivially on $H_{j-q}(J;\Z)$.

For the pattern $T$ the map from
$\Z[D_L/B_C]\otimes_\Z H_{j-q}(J;\Z)$ to the sum of the orbit
summands sends $dB_C\otimes z$ to $d\cdot z$. It is well defined
by the trivial return action, and is an isomorphism on each
summand, with inverse given there by translation by $d^{-1}$.
The orbit map identifies $D_L/B_C$ with $X_L(T)$ as a $D_L$-set.
The second factor is free of rank $m_{j,L}(T)$, which proves
\eqref{eq:permutation}.
\end{proof}

For $K_n$ the covering group is infinite cyclic. Put
$\Lambda=\Z[t,t^{-1}]$, with $t$ the class of $(0,1)$ in
$\Z^2/\Z(1,-n)$. For $\ell\ge1$, the module
$V_\ell=\Lambda/(t^\ell-1)$ has a $\Z$-basis permuted in a single
cycle by $t$. In particular $V_1$ is trivial.
For $T\in\mathcal P_q$ define
\[
 k_j(T)=[z^{j-q}](1+z)^{s(T)+1-q}w(z)^{s(T)+1}.
\]
Let $a_j$ be the sum of $k_j(T)$ over acyclic patterns, and $c_{j,r}$
the sum over patterns with $r$ rising arrows on the cycle. Set these
numbers to zero in negative degrees. In the notation of
Proposition~\ref{prop:betti}, multiplication by $1+z$ gives
\begin{equation}\label{eq:adjacent}
 A_j=a_j+a_{j-1},\qquad C_{j,r}=c_{j,r}+c_{j-1,r}.
\end{equation}

\begin{corollary}\label{cor:order}
Put $U_j=H_j(K_n;\Z)$. There is an isomorphism of $\Lambda$-modules
\begin{equation}\label{eq:infinite}
 U_j\cong
 \Lambda^{C_{j,n}}\oplus V_1^{a_j}\oplus
 \bigoplus_{\substack{0\le r<j\\ r\ne n}}
 V_{|r-n|}^{c_{j,r}} .
\end{equation}
The quotient of $U_j$ by its $\Lambda$-torsion submodule is free of
rank $C_{j,n}$. On that submodule, $t$ has order exactly $M_{j,n}$,
the least period of the remainder in \eqref{eq:affine}.
\end{corollary}
\begin{proof}
In \eqref{eq:permutation} take $L=\Z(1,-n)$. A cycle with $r=n$
has $t$ acting by unit translation on $\Z$. Since $\epsilon_L(T)=1$,
the multiplicity is $h_j(T)$. All other patterns have multiplicity
$k_j(T)$ and orbit length one for paths or $|r-n|$ for a cycle.
This gives \eqref{eq:infinite}.

Since $\Lambda$ is a domain and $t^\ell-1$ kills $V_\ell$,
the finite orbits give exactly the elements annihilated by a nonzero
Laurent polynomial. This submodule is free over $\Z$. For each
$0\le r<j$ the $j$-arrow witness in Proposition~\ref{prop:betti}
has $k_j(T)=1$, so every length in \eqref{eq:period} occurs.
On $V_\ell$ the order is $\ell$ by the basis action. Taking the
least common multiple proves the claim, including order one.
\end{proof}

\begin{proposition}[The equivariant Wang sequence]\label{prop:wang}
For $d\ge1$ write $D_d=\langle t\mid t^d=1\rangle$ for the deck
group of the cover defined by $H_{n,d}$. Put $U_{-1}=0$. The sequence
\begin{equation}\label{eq:wang}
 0\longrightarrow U_j/(t^d-1)U_j
 \longrightarrow H_j(H_{n,d};\Z)
 \longrightarrow \ker(t^d-1:U_{j-1}\to U_{j-1})
 \longrightarrow 0
\end{equation}
admits a splitting over $\Z[D_d]$, with no claim of canonicity.
In particular, as $\Z[D_d]$-modules,
\begin{equation}\label{eq:finite}
 H_j(H_{n,d};\Z)\cong V_1^{A_j}\oplus
 \bigoplus_{0\le r<j} V_{\gcd(d,|r-n|)}^{C_{j,r}},
 \qquad \gcd(d,0)=d.
\end{equation}
Here $V_\ell$ for $\ell\mid d$ is viewed as a $\Z[D_d]$-module via
the quotient map $D_d\to D_\ell$.
\end{proposition}
\begin{proof}
Let $X$ be a $K(G,1)$ and let $X_\infty$ and $X_d$ be the covers
defined by $K_n$ and $H_{n,d}$ respectively. With the left action on
the universal cover, a lift $g$ of $t$ acts on chains by a map
satisfying $g(xc)=(gxg^{-1})(gc)$ for $x$ in the covering subgroup.
Thus the deck action agrees with the conjugation convention of
Proposition~\ref{prop:deck} on both covers. Since lifts of cells of
$X$ give a $\Lambda$-basis and $X_d=X_\infty/\langle t^d\rangle$,
there is a short exact sequence of $\Lambda$-chain complexes
\[
 0\longrightarrow C_*(X_\infty;\Z)
 \xrightarrow{\ t^d-1\ } C_*(X_\infty;\Z)
 \longrightarrow C_*(X_d;\Z)\longrightarrow 0.
\]
The connecting map in homology is $\Lambda$-linear. Taking the
cokernel in degree $j$ and the kernel in degree $j-1$ gives
\eqref{eq:wang}. Its three terms are killed by $t^d-1$, so the maps
are $\Z[D_d]$-linear.

On $\Lambda$ the cokernel is $V_d$ and the kernel is zero. On $V_\ell$, the permutation $t^d$ has
$g=\gcd(d,\ell)$ orbits. The classes of orbit representatives
form a basis of the cokernel and the orbit sums form a basis of
the kernel. Both bases are cycled by $t$ in a single $g$-cycle.
Thus both end terms of \eqref{eq:wang} are permutation modules.

This identification already implies splitting by Lenstra
\cite[p.~302, Propositions (1.1) and (1.2)]{Len}. Indeed a permutation
lattice has vanishing first cohomology on every subgroup of the
finite group by Shapiro's lemma \cite[Chapter III]{BrownBook},
and the right-hand term of \eqref{eq:wang} is itself a permutation lattice.
For finite $p$-groups a corresponding statement over $\Z_p$
appears in \cite[Lemma 5]{MZ}.

Here is an explicit section for the given maps. Write $B$ for the
left term of \eqref{eq:wang}, identified with its image. Choose
one vector $v$ per orbit in the permutation basis of the right
term and lift it to $x$ in the middle term. Let $u$ generate
the stabilizer of $v$ and let $h$ be its order. Then
\[
 y=(u-1)x\in B,\qquad (1+u+\cdots+u^{h-1})y=0.
\]
On a $u$-orbit of length $b$ in a permutation basis of $B$, the norm
multiplies the sum of the coefficients by $h/b$ at each point.
As $h/b$ is a positive integer, that sum is zero in $\Z$. Index
the basis on this orbit by $e_0,\ldots,e_{b-1}$ with $ue_i=e_{i+1}$
modulo $b$. For the coefficients $y_i$ of $y$ put
\[
 z_0=0,\qquad z_i=-\sum_{k=1}^{i}y_k\quad(1\le i<b).
\]
Then $z_{i-1}-z_i=y_i$, including at $i=0$ by the zero sum.
This also works when $b=1$. Combining the orbits gives $z\in B$
such that $y=(u-1)z$. Thus $x-z$ is a stabilizer-fixed lift.
Sending $av$ to $a(x-z)$
for $a\in D_d$ is well defined. Extension by linearity over every
orbit gives a section of the surjection in \eqref{eq:wang}. The
initial lifts are arbitrary, and we assert no compatibility as $d$ varies.

Now \eqref{eq:adjacent} and \eqref{eq:infinite} give \eqref{eq:finite}.
Only the regular part in degree $j$ contributes for $r=n$.
Taking ranks recovers \eqref{eq:affine}.
\end{proof}

One can check the middle term independently. For
$L=\Z(1,-n)+\Z(0,d)$, Proposition~\ref{prop:deck} gives
$\epsilon_L(T)=0$ and $m_{j,L}(T)=h_j(T)$ for every pattern.
Each cyclic pattern has orbit length $\gcd(d,|r-n|)$, exactly
as in \eqref{eq:finite}. For example,
\[
 H_3(H_{2,d};\Z)\cong V_1^{585}\oplus V_{\gcd(d,2)}^{100}\oplus V_d .
\]
This computation identifies the isomorphism type of the middle
term. The fixed lifts above give the stronger assertion about the
maps in \eqref{eq:wang}.

\paragraph{Use of artificial intelligence.}
OpenAI's GPT-6.3 Astra was used to check proofs, search the literature
and help correct errors in the original draft.

\end{document}